\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\U}{\mathcal U}
\newcommand{\Sq}{\mathcal Q}
\newcommand{\W}{\mathcal W}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\artanh}{\operatorname{artanh}}

\title[Light rays converge, angular diameter distances do not]{Vanishing ripples in vacuum spacetimes:\\ light rays converge, angular diameter distances do not}
\author{Chris Ozols}
\date{December 31, 2026}
\subjclass[2020]{83C35 (primary), 35Q76, 53C50 (secondary)}
\keywords{gravitational waves, high-frequency limit, null geodesics, angular diameter distance, polarized vacuum metrics}

\begin{document}

\begin{abstract}
Can ripples in a spacetime be so small that they hardly move the light rays that reach an observer, and still change how large distant objects look? We show that they can. We study polarized crossing gravitational waves with two symmetries, a boost and a translation, on a bounded coordinate chart. The observer sits at the edge of the chart, where the metric is flat, and looks into the past. For every $B>0$ and $0<\eta<1$ there are a fixed wave amplitude and exact solutions $g_h$ of Einstein's vacuum equations with ripples of size $h$ whose components converge, as $h\to0$, at the rate $O(h)$ to those of a smooth metric $g_0$, with bounded first derivatives and second derivatives $O(1/h)$. In two sky patches $|a|,|b|<B$, where $a,b$ are angular coordinates, the positions and velocities of all light rays up to affine length $1$, at unit observed frequency, converge at the same rate in the coordinates of the chart, and there are no points conjugate to the observer. But the angular diameter distances do not converge. In the same direction and at the same affine length, for all affine lengths between $\frac12$ and $1$ at once, the distance for $g_h$ is smaller than the one for $g_0$ by more than a fixed $d>0$ where $\cos(2a/h)\ge\eta$, and larger by more than $d$ where $\cos(2a/h)\le-\eta$. The constants depend on $B$ and $\eta$. The metric $g_0$ is not a vacuum metric: its Ricci tensor is that of two crossing beams of null matter, a known effect of high-frequency waves. The two theorems and the corollary on shares of the sky have been proved in Lean~4, up to differences listed in Section~\ref{sec:provenance}. The question and the proofs were found by AI systems, as described in the same section.
\end{abstract}

\maketitle

\section{Introduction}

Take a spacetime with rapid ripples, and replace its metric by a smooth one that keeps the average effect of the ripples. Suppose that the light rays that reach an observer from some part of the sky follow nearly the same paths in both spacetimes. Does a small distant object then look equally large in both?

The apparent size is measured by the \emph{angular diameter distance} $D$ (also called area distance, see~\cite{Per04}). A thin beam of light rays that fills the solid angle $d\omega$ at the observer has cross-sectional area $D^2d\omega$ further out. So a tiny object of given area looks larger if $D$ is smaller. The rays give a map from directions to points, and $D$ is computed from the first derivatives of this map with respect to the direction. Uniform convergence of maps does not imply convergence of their derivatives. But the metrics are not free here: they have to solve Einstein's vacuum equations, which tie the ripples, the focusing of light and the smooth limit together.

The question matters because the smooth limit is what one would like to compute with. High-frequency limits of vacuum metrics were studied by Burnett~\cite{Bur89}; see the survey~\cite{HL24}. One considers metrics $g_h\to g_0$ with errors $O(h)$, bounded first derivatives and second derivatives $O(1/h)$. The limit $g_0$ need not be a vacuum metric. The ripples can leave behind the curvature of an effective massless matter field. If $g_0$ predicts the light rays correctly, one may hope that it also predicts apparent sizes. The precise question is this. Fix an open set of directions at the observer and an interval of affine length. Suppose that in this setting the rays in these directions converge uniformly on this interval, and that for no metric they contain points conjugate to the observer there. Must the angular diameter distances converge, at least in measure on this part of the sky?

The answer is no, and it is no even if the rays and their velocities converge at the rate $O(h)$ (Theorem~\ref{thm:stripes}). In our examples two patches of the sky, which can be chosen as large as we like, contain alternating stripes whose width is proportional to $h$. On some of them $D$ is smaller than the smooth prediction by a fixed amount, on others it is larger, and this persists through a whole range of distances. The amplitude of the waves is fixed, and only $h$ tends to zero.

Both things can be true for the following reason. Let $a$ be an angular coordinate on the sky. Schematically, the ripples displace the ray with direction $a$ by an amount like $\kappa h\sin(2a/h)$ with a small constant $\kappa$. This tends to zero. But neighboring rays are displaced differently, and the derivative $2\kappa\cos(2a/h)$ of the displacement does not tend to zero. So single rays barely move, while the spacing of neighboring rays changes at the same small angular scale $h$. The stripes come from interference. Our solutions contain two crossing waves with the phases $(\log u)/h$ and $(\log v)/h$, where $u$ and $v$ are null coordinates. Along a ray from the observer $u/v$ is nearly the constant $e^{2a}$. So the difference of the phases is nearly the constant $2a/h$, and the interference of the two waves does not average out along the ray.

\subsection*{What was known}
Exact vacuum families with non-vacuum limits are known. Green and Wald~\cite[Section~III]{GW13} give a family of polarized vacuum Gowdy metrics, Huneau and Luk~\cite[Theorem~4.2]{HL18} construct polarized $\mathbb U(1)$-symmetric families whose limits contain several families of null dust, for phases that are angularly separated and have nearly constant gradients, and Touati~\cite[Theorem~1.3]{Tou24} constructs families without symmetry with metric errors of the order of the wavelength. Szybka, Zychowicz and Hunik~\cite{SZH26} compute the high-frequency limit of standing cylindrical waves. In the parts of these papers that we read, light rays from an observer and distances are not studied. Al\`i and Hunter~\cite{AH07} derive asymptotic, not exact, vacuum solutions in which the waves vary across the rays on the scale of the square root of the wavelength. Harte~\cite[(43)]{Har15} computes the area distance in exact plane waves.

The general idea that close metrics can spread beams differently has been in print. Green and Wald~\cite[Section~4.3]{GW14} point out that the shear and convergence of a bundle of geodesics depend on the Riemann curvature, so that observables can differ considerably from those of the averaged background; in their setting the geodesics may differ as well. Bentivegna, Korzy\'nski, Hinder and Gerlicher~\cite[Sections~3.2 and~4.6]{BKHG17} observe that in black-hole lattices the metric tensor and the Christoffel symbols converge to those of a homogeneous model while the curvature does not. Their numerical computations, extrapolated to the limit, indicate that the luminosity distance at a fixed low redshift keeps a nonzero difference from that of the fitted homogeneous model. In the opposite direction, Luk and Rodnianski~\cite[Section~1.4.2]{LR20} show for vacuum metrics with additional angular regularity that, along a subsequence, the expansions of the null hypersurfaces converge strongly in $L^p$ for $p<\infty$, while the shears have only weak limits. They use a double null foliation adapted to the waves and derivatives along its sections. Our metrics are regular in this sense for the foliation by $u$ and $v$, because they do not depend on the transverse coordinates $b$ and $Z$. But the light cone of our observer is not adapted to it: neighboring rays from the observer meet the ripples with different phases, and the phase changes on the angular scale $h$. So their result says nothing about the cross-sections of the observer's beams.

\section{The model and the results}\label{sec:model}

\subsection*{The chart and the metrics}
Fix $B>0$ and let
\[
\delta=\tfrac18e^{-3B},\qquad q=-\tfrac14\delta,\qquad M=4e^B .
\]
We use null coordinates $u,v$, a boost coordinate $b$ and a translation coordinate $Z$ on
\[
\U=\bigl\{(u,v,b,Z):\ q<u,v<M,\ u+v>0,\ |b|<B+8/\delta,\ |Z|<3\bigr\}.
\]
The Minkowski metric has the form
\begin{equation}\label{eq:cart}
\begin{gathered}
-du\,dv+\bigl(\tfrac{u+v}2\bigr)^2db^2+dZ^2=-dT^2+dX^2+dY^2+dZ^2,\\
T=\tfrac{u+v}2\cosh b,\qquad X=\tfrac{u-v}2,\qquad Y=\tfrac{u+v}2\sinh b ,
\end{gathered}
\end{equation}
so $\partial_b$ generates boosts in the $(T,Y)$-plane. Let $\theta(y)=e^{-1/y}$ for $y>0$ and $\theta(y)=0$ for $y\le0$, and let
\[
A(x)=\frac{\theta(x/\delta-1)}{\theta(x/\delta-1)+\theta(2-x/\delta)} .
\]
This is a smooth function with values in $[0,1]$ that vanishes for $x\le\delta$ and equals $1$ for $x\ge2\delta$. For an amplitude $\eps>0$ put
\begin{equation}\label{eq:rho}
\rho(x)=x-2\eps^2\int_0^x\!\!\int_0^yA(t)^2\,dt\,dy,\qquad R(u,v)=\tfrac12\bigl(\rho(u)+\rho(v)\bigr).
\end{equation}
For smooth functions $P,G$ of $(u,v)$ let
\begin{equation}\label{eq:metric}
g=-e^{2(G+P)}\,du\,dv+R^2e^{2P}\,db^2+e^{-2P}\,dZ^2 ,\qquad
g_0=-du\,dv+R^2\,db^2+dZ^2 .
\end{equation}
These metrics are invariant under translations of $b$ and $Z$. The metric $g_0$ is $g$ for $P=G=0$. Locally, $g$ has the form of the polarized Gowdy metrics in~\cite{GW13}.

Let $\Sq=[q,M]^2$ and $h>0$. A \emph{wave} for $(B,\eps,h)$ is a pair of functions $P,G$ that are smooth on a neighborhood of $\Sq$ and satisfy on $\Sq$
\begin{gather}
4RP_{uv}+\rho'(v)P_u+\rho'(u)P_v=0,\label{eq:W1}\\
\rho'(u)G_u=2RP_u^2-\eps^2A(u)^2,\qquad \rho'(v)G_v=2RP_v^2-\eps^2A(v)^2,\label{eq:W2}\\
P=G=0\quad\text{if }u,v\le\delta,\label{eq:W3}\\
\sqrt{R(x,q)}\,P(x,q)=\sqrt{R(q,x)}\,P(q,x)=\eps hx A(x)\sin\frac{\log x}h\quad\text{for }\delta<x\le M.\label{eq:W4}
\end{gather}
Equation~\eqref{eq:W1} is a linear wave equation, \eqref{eq:W2} are the constraints, and~\eqref{eq:W4} prescribes two incoming waves with the amplitude $\eps$ of $\partial P$ and local wavelength proportional to $h$.

\begin{theorem}\label{thm:vacua}
For every $B>0$ there are $\eps_*>0$ and $C>0$ that depend only on $B$ such that the following holds for all $0<\eps<\eps_*$.
\begin{enumerate}
\item[(i)] $g_0$ is a smooth Lorentz metric on $\U$ and equals the flat metric~\eqref{eq:cart} where $u,v<\delta$. Its Ricci tensor is
\begin{equation}\label{eq:dust}
\Ric(g_0)=\frac{\eps^2A(u)^2}{R}\,du^2+\frac{\eps^2A(v)^2}{R}\,dv^2 .
\end{equation}
Its $uu$ component is positive at the point $(1,1,0,0)$ of\/ $\U$. So $g_0$ is not a vacuum metric.
\item[(ii)] For every $0<h\le1$ there is a wave for $(B,\eps,h)$, and it is unique on $\Sq$.
\item[(iii)] For every $0<h\le1$ and every wave for $(B,\eps,h)$, the metric $g$ is a smooth Lorentz metric on $\U$ with $\Ric(g)=0$, and it equals the flat metric~\eqref{eq:cart} where $u,v<\delta$. In the coordinates $(u,v,b,Z)$ all components satisfy
\begin{equation}\label{eq:bounds}
|g-g_0|\le Ch,\qquad|\partial g|\le C,\qquad|\partial^2g|\le C/h\qquad\text{on }\U .
\end{equation}
\end{enumerate}
\end{theorem}

By~\eqref{eq:dust} the scalar curvature of $g_0$ is zero, and its Einstein tensor is that of two crossing beams of null matter with the nonnegative densities $\eps^2A^2/R$ (up to units). That vacuum waves leave such a trace in the limit is known~\cite{Bur89,GW13,HL18}.

\subsection*{The observer, the rays and the distance}
By~\eqref{eq:cart} the part of $\U$ with $u,v<\delta$ is a piece of Minkowski space. The observer is the origin $O$ of the coordinates $(T,X,Y,Z)$, with the future unit vector $-\partial_T$. In the chart, $O$ belongs to the edge $u+v=0$, which $\U$ leaves out (see Remark~\ref{rem:glue}). For $\sigma\in\{1,-1\}$ and $a,b\in\R$ let $N=\cosh a\cosh b$. The formula
\begin{equation}\label{eq:start}
(u,v,b,Z)=\bigl(\tfrac sNe^a,\ \tfrac sNe^{-a},\ b,\ \sigma\tfrac sN\bigr),\qquad\text{that is,}\quad(T,X,Y,Z)=s\,(1,n),
\end{equation}
with
\[
n=\Bigl(\frac{\tanh a}{\cosh b},\ \tanh b,\ \frac\sigma{\cosh a\cosh b}\Bigr),\qquad|n|=1,
\]
describes the light ray that leaves $O$ into the past in the direction $n$. Its affine length $s$ is normalized to unit observed frequency, which means that $|g(k,\partial_T)|=1$ at $O$ for the velocity $k$ of the ray. The vectors $\partial_an$ and $\partial_bn$ are orthogonal and have the lengths $1/(\cosh a\cosh b)$ and $1/\cosh b$. So the solid angle is
\begin{equation}\label{eq:solid}
d\omega=\frac{da\,db}{\cosh a\cosh^2b}.
\end{equation}
The conditions $\sigma=\pm1$, $|a|<B$, $|b|<B$ describe two open patches of the sky. They leave out the directions near the plane $Z=0$.

For $g$ as in Theorem~\ref{thm:vacua}(iii) let $x_h(s)$ and $k_h(s)$ be the position and the velocity, in the coordinates $(u,v,b,Z)$, of the affinely parametrized null geodesic of $g$ that is given by~\eqref{eq:start} for small $s$. At $s=0$ we use the limits, so $x_h(0)=(0,0,b,0)$. The angular diameter distance $D_h(s)\ge0$ in the direction $(\sigma,a,b)$ is defined by
\begin{equation}\label{eq:D}
D_h(s)^2=\cosh a\cosh^2b\,\bigl(g(\tau_1,\tau_1)g(\tau_2,\tau_2)-g(\tau_1,\tau_2)^2\bigr)^{1/2},\qquad\tau_1=\partial_ax_h(s),\ \tau_2=\partial_bx_h(s).
\end{equation}
This is area divided by solid angle. We write $x_0,k_0,D_0$ for the same quantities for $g_0$, and $|\cdot|_\infty$ for the maximum norm in $\R^4$.

\begin{theorem}\label{thm:stripes}
Let $B>0$ and $0<\eta<1$. There are positive numbers $\eps,C,d$ and $h_*\le1$ that depend only on $B$ and $\eta$ such that the statements {\rm(i)--(iii)} of Theorem~\ref{thm:vacua} hold for this $\eps$ with this $C$, and such that the following is true for every $0<h<h_*$, for the wave for $(B,\eps,h)$ and for all directions $\sigma=\pm1$, $|a|<B$, $|b|<B$.
\begin{enumerate}
\item[(i)] The rays of $g$ and $g_0$ exist and stay in $\U$ for $0<s\le1$, and
\[
|x_h(s)-x_0(s)|_\infty+|k_h(s)-k_0(s)|_\infty\le Ch\qquad(0\le s\le1).
\]
\item[(ii)] $D_h(s)\ge s/2$ and $D_0(s)\ge s/2$ for $0\le s\le1$. So these rays contain no points conjugate to the observer for $0<s\le1$.
\item[(iii)] For all $\frac12\le s\le1$,
\[
\begin{aligned}
D_h(s)&<D_0(s)-d&&\text{if }\cos(2a/h)\ge\eta,\\
D_h(s)&>D_0(s)+d&&\text{if }\cos(2a/h)\le-\eta .
\end{aligned}
\]
\end{enumerate}
\end{theorem}

The metric $g_0$ and the numbers $\eps$ and $d$ do not depend on $h$. Both kinds of stripes occur if $h<2B/\pi$: take $a=0$ and $a=\pi h/2$.

\begin{corollary}\label{cor:share}
In the situation of Theorem~\ref{thm:stripes}, each of the two kinds of stripes covers a fraction of the whole sky that tends to
\[
\frac{\arccos\eta}\pi\cdot\frac2\pi\tanh B\arctan(\sinh B)\qquad\text{as }h\to0 .
\]
So for every $f<1$ there are $B$ and $\eta$ such that for all small $h$ the inequality $|D_h(s)-D_0(s)|>d$ holds for all $\frac12\le s\le1$ on a set of directions that covers more than the fraction $f$ of the sky. In particular, for these $s$, $D_h(s)$ does not converge to $D_0(s)$ in measure on the two patches.
\end{corollary}

\begin{proof}
By~\eqref{eq:solid} the solid angle of the two patches is
\[
2\int_{-B}^B\sech a\,da\int_{-B}^B\sech^2b\,db=8\arctan(\sinh B)\tanh B .
\] The indicator function of $\{\cos(2a/h)\ge\eta\}$ has the period $\pi h$ in $a$ and the mean $\frac1\pi\arccos\eta$. So its integral against the continuous density $\sech a$ over $[-B,B]$ tends to $\frac1\pi\arccos\eta$ times the integral of the density. The same is true for $\{\cos(2a/h)\le-\eta\}$. We divide by $4\pi$. The sum of the two fractions tends to $1$ if $B\to\infty$ and $\eta\to0$ after $h\to0$.
\end{proof}

\begin{remark}[The observer as an interior point; not formalized]\label{rem:glue}
Let $\mathcal B$ be the ball $T^2+X^2+Y^2+Z^2<(\delta/8)^2$ in Minkowski space. For points of $\mathcal B$ with $T>|Y|$ the coordinates in~\eqref{eq:cart} satisfy $-\delta/8<u,v<\delta/4$. We glue $\mathcal B$ to $\U$ along the set of those points of $\mathcal B$ with $T>|Y|$ and $|\artanh(Y/T)|<B+8/\delta$, where both metrics are flat and agree. The result is a Hausdorff space: if a sequence in the common part converges in $\U$, then its coordinates $u,v,b,Z$ converge with $u+v>0$ and $|b|<B+8/\delta$, so if it also converges in $\mathcal B$, then the limit lies in the common part. Thus $O$ is an interior point of a smooth Lorentzian manifold, with the same ball for all $h$, and the rays start at $O$ as straight lines.
\end{remark}

\subsection*{Limits of the result}
The spacetimes are special and local. They have two symmetries and live on a bounded chart. So the result shows what an averaged metric can miss, not how often this happens in nature. The amplitude $\eps$ has to be small in terms of $B$ and $\eta$, and the proof gives no useful value of $d$. Nothing is claimed between the stripes, for $s<\frac12$, or for directions near $Z=0$. Distances are compared in the same direction and at the same affine length, not at the same redshift. Finally, $D$ describes infinitesimal beams. An object of fixed angular size covers many stripes when $h$ is small, and we make no statement about it. In the research behind this paper there are also longer arguments, for other families of waves, about prescribed patterns of magnification over almost the whole sky, the convergence of areas averaged over the sky and bounds for the mean distance. They are not part of this paper.

\section{The vacuum metrics}

\subsection*{Conventions}
In the proofs, $K$ denotes positive constants that depend only on $B$ and may change from line to line, and $O(X)$ denotes a quantity of absolute value at most $KX$. These bounds hold uniformly for $0<\eps\le\eps_1$, $0<h\le1$ and for all points and directions in question. Here $\eps_1\le1$ depends only on $B$, and we decrease it finitely many times. Terms with a factor $A(x)$ are understood to be $0$ for $x\le\delta$, also if another factor is not defined there. We use the following simple fact several times.

\begin{lemma}\label{lem:osc}
Let $c\in C^1[l,r]$ and $\varphi\in C^2[l,r]$ with $|\varphi'|\ge\nu>0$. Then
\[
\Bigl|\int_l^rc\cos\frac\varphi h\,dy\Bigr|\le h\Bigl(\frac{2\sup|c|}\nu+(r-l)\Bigl(\frac{\sup|c'|}\nu+\frac{\sup|c|\sup|\varphi''|}{\nu^2}\Bigr)\Bigr).
\]
\end{lemma}

\begin{proof}
Integrate $c\cos(\varphi/h)=h\,(c/\varphi')\,(\sin(\varphi/h))'$ by parts.
\end{proof}

Let $I=(q-\frac\delta{16},M+\frac\delta{16})$, a slightly larger interval than $[q,M]$. We take $16M\eps_1^2\le1$. By~\eqref{eq:rho},
\begin{equation}\label{eq:rhobounds}
\tfrac34\le\rho'\le1,\qquad\rho''=-2\eps^2A^2,\qquad\rho(x)=x+O(\eps^2)\qquad\text{on }I,
\end{equation}
$\rho(x)=x$ for $x\le\delta$, and $\frac34x\le\rho(x)\le x$ for $0\le x\in I$. If $u,v\in I$ and $\max(u,v)\ge\delta$, then
\begin{equation}\label{eq:Rlow}
R\ge\tfrac12\bigl(\delta-\tfrac\delta4-\tfrac\delta{16}\bigr)\ge\tfrac14\delta .
\end{equation}
If $u,v\le\delta$, then $R=\frac12(u+v)$. In particular $R>0$ on $\U$, and $g$ and $g_0$ are smooth Lorentz metrics on $\U$ if $P$ and $G$ are smooth.

\begin{lemma}\label{lem:ricci}
Let $\W=4RP_{uv}+\rho'(v)P_u+\rho'(u)P_v$. Where $R>0$, the metric $g$ in~\eqref{eq:metric} has
\[
\begin{gathered}
R\Ric_{uu}=\eps^2A(u)^2+\rho'(u)G_u-2RP_u^2,\qquad R\Ric_{vv}=\eps^2A(v)^2+\rho'(v)G_v-2RP_v^2,\\
\Ric_{uv}=-2(G_{uv}+P_uP_v)-\frac\W{2R},\qquad\Ric_{bb}=Re^{-2G}\,\W,\qquad\Ric_{ZZ}=-\frac{e^{-2G-4P}}R\,\W ,
\end{gathered}
\]
and all other components of the Ricci tensor vanish.
\end{lemma}

\begin{proof}
Write $g=-e^{2C}du\,dv+e^{2c_1}db^2+e^{2c_2}dZ^2$ with $C=G+P$, $c_1=\log R+P$ and $c_2=-P$. Let $i$ stand for $b$ or $Z$, with $c_b=c_1$ and $c_Z=c_2$. The nonzero Christoffel symbols are
\begin{gather*}
\Gamma^u_{uu}=2C_u,\qquad\Gamma^v_{vv}=2C_v,\qquad\Gamma^i_{iu}=\Gamma^i_{ui}=(c_i)_u,\qquad\Gamma^i_{iv}=\Gamma^i_{vi}=(c_i)_v,\\
\Gamma^u_{ii}=2e^{2c_i-2C}(c_i)_v,\qquad\Gamma^v_{ii}=2e^{2c_i-2C}(c_i)_u .
\end{gather*}
With $\Sigma=c_1+c_2=\log R$, the contraction of the curvature tensor gives
\begin{align*}
\Ric_{uu}&=2C_u\Sigma_u-\textstyle\sum_i\bigl((c_i)_{uu}+(c_i)_u^2\bigr),\qquad
\Ric_{uv}=-2C_{uv}-\textstyle\sum_i\bigl((c_i)_{uv}+(c_i)_u(c_i)_v\bigr),\\
\Ric_{ii}&=2e^{2c_i-2C}\bigl(2(c_i)_{uv}+(c_i)_u\Sigma_v+(c_i)_v\Sigma_u\bigr),
\end{align*}
and $\Ric_{vv}$ by symmetry. The other components vanish because of the symmetries $b\mapsto-b$ and $Z\mapsto-Z$. Now insert $C,c_1,c_2$. We have $R_u=\frac12\rho'(u)$, $R_v=\frac12\rho'(v)$, $R_{uv}=0$ and $R_{uu}=\frac12\rho''(u)=-\eps^2A(u)^2$. So
\[
\Ric_{uu}=-\frac{R_{uu}}R+\frac{2(C_u-P_u)R_u}R-2P_u^2,\quad
\Ric_{uv}=-2G_{uv}-2P_{uv}-\frac{R_uP_v+R_vP_u}R-2P_uP_v,
\]
which are the claimed formulas. In the bracket in $\Ric_{ii}$, the part $\log R$ of $c_1$ contributes $2(\log R)_{uv}+2(\log R)_u(\log R)_v$, which is $0$, and $\pm P$ contributes $\pm\W/(2R)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vacua}(i) and the vacuum equations]
For $P=G=0$, Lemma~\ref{lem:ricci} gives~\eqref{eq:dust}. The point $(1,1,0,0)$ lies in $\U$, and $A(1)=1$ because $2\delta<1$. Now let $(P,G)$ be a wave. Differentiating the first equation in~\eqref{eq:W2} with respect to $v$ and using~\eqref{eq:W1}, we get $\rho'(u)G_{uv}=P_u(\rho'(v)P_u+4RP_{uv})=-\rho'(u)P_uP_v$, so
\begin{equation}\label{eq:Guv}
G_{uv}=-P_uP_v .
\end{equation}
With~\eqref{eq:W1} and~\eqref{eq:W2} all terms in Lemma~\ref{lem:ricci} vanish, and $\Ric(g)=0$. If $u,v<\delta$, then $P=G=0$ and $R=\frac12(u+v)$, so $g$ and $g_0$ are the flat metric~\eqref{eq:cart}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vacua}(ii)]
Let $f(x)=\eps hxA(x)\sin(\frac1h\log x)$. This is smooth on $I$, vanishes for $x\le\delta$, and
\begin{equation}\label{eq:f}
f=O(\eps h),\qquad f'=\eps A(x)\cos\tfrac{\log x}h+O(\eps h),\qquad f''=O(\eps/h).
\end{equation}
Let $\chi$ be a smooth function on $\R$ with $\chi=0$ on $(-\infty,\frac\delta8]$ and $\chi=1$ on $[\frac\delta4,\infty)$, and let $k=\chi(R)\rho'(u)\rho'(v)/(16R^2)$ where $R>\frac\delta8$ and $k=0$ elsewhere. This is a smooth function on $I^2$, and its derivatives of any fixed order are bounded uniformly in $\eps$. We solve
\begin{equation}\label{eq:volterra}
w(u,v)=f(u)+f(v)-\int_q^u\!\!\int_q^vk(x,y)w(x,y)\,dy\,dx\qquad\text{on }I^2 .
\end{equation}
The $n$th iterate of the integral operator maps a function bounded by $c$ to one bounded by $cK^n/(n!)^2$. So there is exactly one bounded continuous solution, and $w=O(\eps h)$. The same is true on every rectangle in $I^2$ that contains $(q,q)$. Therefore $w=0$ if $u,v\le\delta$, since $f$ vanishes there. Differentiation gives
\begin{equation}\label{eq:wu}
w_u=f'(u)-\int_q^vk(u,y)w(u,y)\,dy,\qquad w_v=f'(v)-\int_q^uk(x,v)w(x,v)\,dx .
\end{equation}
If $w$ is of class $C^m$, then so are $w_u$ and $w_v$. Hence $w$ is smooth.

Let $P=w/\sqrt R$ where $R>\frac\delta8$, and $P=0$ where $u,v<\delta$. By~\eqref{eq:Rlow} these two open sets cover $I^2$, and on their intersection $w=0$. So $P$ is smooth. Where $R>0$, the identity
\begin{equation}\label{eq:subst}
(\sqrt RP)_{uv}+\frac{\rho'(u)\rho'(v)}{16R^2}\sqrt RP=\frac{\W}{4\sqrt R}
\end{equation}
holds, because $(\sqrt R)_{uv}=-\frac14R^{-3/2}R_uR_v$. By~\eqref{eq:volterra}, $w_{uv}=-kw$. This gives~\eqref{eq:W1} where $\max(u,v)\ge\delta$, and elsewhere~\eqref{eq:W1} is trivial. Let $H_1$ and $H_2$ be the right sides of~\eqref{eq:W2} divided by $\rho'(u)$ and $\rho'(v)$. As in the proof of~\eqref{eq:Guv}, \eqref{eq:W1} gives $\partial_vH_1=-P_uP_v=\partial_uH_2$. So there is a smooth function $G$ on $I^2$ with $G_u=H_1$, $G_v=H_2$ and $G(q,q)=0$. It vanishes for $u,v\le\delta$, since $H_1$ and $H_2$ do. Thus $(P,G)$ is a wave.

Conversely, let $(P,G)$ be any wave, and let $w=\sqrt RP$ where $\max(u,v)\ge\delta$ and $w=0$ elsewhere on $\Sq$. This function is smooth, since $P=0$ for $u,v\le\delta$. By~\eqref{eq:subst} it satisfies $w_{uv}=-kw$ on $\Sq$, and by~\eqref{eq:W4} it equals $f$ on the two edges. So it satisfies~\eqref{eq:volterra} on $\Sq$ and is the function $w$ from above. This determines $P$ on $\Sq$, and~\eqref{eq:W2} and~\eqref{eq:W3} determine $G$.
\end{proof}

\begin{lemma}\label{lem:est}
Every wave satisfies on $\Sq$
\begin{align}
P&=O(\eps h),& P_u&=\frac{\eps A(u)}{\sqrt R}\cos\frac{\log u}h+O(\eps h),& \partial P&=O(\eps),&\partial^2P&=O(\eps/h),\label{eq:Pest}\\
G&=O(\eps^2h),& G_u&=\frac{\eps^2A(u)^2}{\rho'(u)}\cos\frac{2\log u}h+O(\eps^2h),&\partial G&=O(\eps^2),&\partial^2G&=O(\eps^2/h),\label{eq:Gest}
\end{align}
and the same formulas with $u$ and $v$ exchanged.
\end{lemma}

\begin{proof}
Where $u,v\le\delta$ everything is $0$. Elsewhere $R\ge\frac14\delta$, and $P=w/\sqrt R$. By~\eqref{eq:f} and~\eqref{eq:wu}, $w_u=\eps A(u)\cos(\frac1h\log u)+O(\eps h)$. Differentiating~\eqref{eq:wu} once more we get $w_{uu}=O(\eps/h)$ and $w_{uv}=O(\eps h)$. This gives~\eqref{eq:Pest}. Consequently
\[
2RP_u^2-\eps^2A(u)^2=\eps^2A(u)^2\Bigl(2\cos^2\frac{\log u}h-1\Bigr)+O(\eps^2h),
\]
and~\eqref{eq:W2} gives the formula for $G_u$. The bounds for $\partial G$ and $\partial^2G$ follow from~\eqref{eq:W2} and~\eqref{eq:Guv}. Finally, we integrate $G_u$ from $(q,q)$ to $(u,q)$ and $G_v$ from there to $(u,v)$. Lemma~\ref{lem:osc} with $\varphi=2\log x$ on the part $x\ge\delta$ gives $G=O(\eps^2h)$.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:bounds}]
The components of $g$ are $-\frac12e^{2(G+P)}$, $R^2e^{2P}$ and $e^{-2P}$. By Lemma~\ref{lem:est} the exponents are $O(\eps h)$, their first derivatives are $O(\eps)$ and their second derivatives are $O(\eps/h)$. The function $R^2$ and its derivatives up to order $2$ are bounded. This proves~\eqref{eq:bounds}, and Theorem~\ref{thm:vacua} holds with $\eps_*=\eps_1$.
\end{proof}

\section{Rays and beams}

Let $(P,G)$ be a wave and put $Q=G+2P$. By Lemma~\ref{lem:est}, \eqref{eq:W1} and~\eqref{eq:Guv},
\begin{equation}\label{eq:Q}
Q=O(\eps h),\qquad\partial Q=O(\eps),\qquad Q_{uv}=-P_uP_v-\frac{\rho'(v)P_u+\rho'(u)P_v}{2R}=O(\eps).
\end{equation}
The quotient in $Q_{uv}$ is understood to be $0$ where $u,v\le\delta$, since $P=0$ there. It is essential that the mixed derivative $Q_{uv}$ is bounded, while $Q_{uu}$ and $Q_{vv}$ can be of the size $1/h$. For $g_0$ all formulas in this section hold with $P=G=Q=0$.

Fix a direction $(\sigma,a,b)$ with $|a|,|b|<B$. We use $z=|Z|$ as the parameter. Let $U,V,\alpha,S$ be the functions of $z\ge0$ with
\begin{equation}\label{eq:ray}
\begin{gathered}
U'=e^{\alpha-Q},\qquad V'=e^{-\alpha-Q},\qquad\alpha'=-Q_uU'+Q_vV',\qquad S'=Ne^{-2P},\\
U(0)=V(0)=S(0)=0,\qquad\alpha(0)=a,
\end{gathered}
\end{equation}
where $P$, $Q$ and their derivatives are evaluated at $(U,V)$.

\begin{lemma}\label{lem:ray}
As long as the points $(U,V,b,\sigma z)$, $z>0$, stay in $\U$, they form the null geodesic of $g$ with the initial segment~\eqref{eq:start}, and $S$ is its affine length. So its velocity is $k_h=(U',V',0,\sigma)/S'$.
\end{lemma}

\begin{proof}
The metric $\hat g=e^{2P}g=-e^{2Q}du\,dv+R^2e^{4P}db^2+dZ^2$ has the same null geodesics as $g$, and if $z$ is an affine parameter for $\hat g$, then a parameter $S$ with $dS=\mathrm{const}\cdot e^{-2P}dz$ is affine for $g$. A curve with constant $b$ and with $Z=\sigma z$ is a geodesic of $\hat g$ with affine parameter $z$ if $U''=-2Q_uU'^2$ and $V''=-2Q_vV'^2$. These equations follow from~\eqref{eq:ray}: for example $U''=U'(\alpha'-Q_uU'-Q_vV')=-2Q_uU'^2$. The curve is null because $e^{2Q}U'V'=1$. For small $z$ we have $P=Q=0$, hence $U=e^az$, $V=e^{-a}z$ and $S=Nz$, which is~\eqref{eq:start}.
\end{proof}

We decrease $\eps_1$ so that $|Q|,|2P|\le\frac1{32}$. As long as $|\alpha-a|\le\frac1{32}$, we have
\begin{equation}\label{eq:speed}
0.9\,e^a\le U'\le1.1\,e^a,\qquad0.9\,e^{-a}\le V'\le1.1\,e^{-a},\qquad0.9N\le S'\le1.1N .
\end{equation}
So for $z\le2$ we have $0\le U,V\le2.2e^B<M$ and $\alpha'=O(\eps)$. We decrease $\eps_1$ again so that this implies $|\alpha-a|\le\frac1{64}$ for $z\le2$. Hence the solution exists for $0\le z\le2$, satisfies~\eqref{eq:speed}, and depends smoothly on $(z,a,b)$. For $0<z\le2$ the ray lies in $\U$. Since $S(2)\ge1.8$, for every $s\in[0,1]$ there is exactly one $z\in[0,2]$ with $S(z)=s$.

\begin{lemma}\label{lem:close}
For $0\le z\le2$ we have $\alpha-a=O(\eps h)$ and
\[
U'-e^a,\ V'-e^{-a},\ S'-N=O(\eps h),\qquad U-e^az,\ V-e^{-a}z,\ S-Nz=O(\eps hz).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:est}, $Q_uU'$ is, up to $O(\eps h)$, the sum of $c_1\cos(\frac1h\log U)$ and $c_2\cos(\frac2h\log U)$ with
\[
c_1=2\eps A(U)U'R^{-1/2},\qquad c_2=\eps^2A(U)^2U'/\rho'(U).
\]
Both terms vanish unless $U\ge\delta$. On the interval where $U\ge\delta$, the functions $c_1,c_2$ and their $z$-derivatives are $O(\eps)$, because $U''=-2Q_uU'^2=O(\eps)$ and $R\ge\frac14\delta$. There $(\log U)'=U'/U\ge0.9e^{-B}/M$, and $(\log U)''$ is bounded. By Lemma~\ref{lem:osc} the integral of $Q_uU'$ over $[0,z]$ is $O(\eps h)$. The same is true for $Q_vV'$, so $\alpha-a=O(\eps h)$. The other claims follow from~\eqref{eq:ray}, $Q=O(\eps h)$ and $P=O(\eps h)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stripes}(i), for every $\eps\le\eps_1$]
Let $0\le s\le1$, let $S(z)=s$, and let $z_0=s/N$ be the parameter of the ray of $g_0$ at the affine length $s$. By Lemma~\ref{lem:close}, $N|z-z_0|=|Nz-S(z)|=O(\eps h)$, so
\begin{equation}\label{eq:zz0}
z-z_0=O(\eps h),\qquad U(z)-e^az_0=O(\eps h),\qquad V(z)-e^{-a}z_0=O(\eps h).
\end{equation}
The coordinates $b$ agree, and the coordinates $Z$ differ by $|z-z_0|$. By Lemma~\ref{lem:close} the velocities $(U',V',0,\sigma)/S'$ and $(e^a,e^{-a},0,\sigma)/N$ differ by $O(\eps h)$.
\end{proof}

\begin{lemma}\label{lem:beam}
Let $J$ be the solution of
\begin{equation}\label{eq:J}
J''=4e^{-2Q}Q_{uv}J,\qquad J(0)=0,\quad J'(0)=1,
\end{equation}
where $Q$ and $Q_{uv}$ are evaluated at $(U,V)$. Then $\partial_aU=JU'$ and $\partial_aV=-JV'$ at fixed $z$. If $J(z)>0$, $z>0$ and $S(z)=s$, then
\begin{equation}\label{eq:area}
D_h(s)^2=\cosh a\cosh^2b\;R(U,V)\,J(z).
\end{equation}
\end{lemma}

\begin{proof}
The first claim is the Jacobi equation for the geodesics of the surface metric $-e^{2Q}du\,dv$, whose curvature is $4e^{-2Q}Q_{uv}$. Here is a direct check. Write $Q'=Q_uU'+Q_vV'$ for the derivative along the ray, and let
\[
\xi=JU',\qquad\zeta=-JV',\qquad\beta=J'-JQ'.
\]
We show that $(\xi,\zeta,\beta)$ solves the linearization of the equations for $(U,V,\alpha)$ in~\eqref{eq:ray}. The initial values are $(0,0,1)$, so then $(\xi,\zeta,\beta)=\partial_a(U,V,\alpha)$. First,
\[
\xi'=J'U'-2JQ_uU'^2=U'(\beta-Q_u\xi-Q_v\zeta),\qquad \zeta'=-J'V'+2JQ_vV'^2=V'(-\beta-Q_u\xi-Q_v\zeta).
\]
The linearization of $\alpha'=-Q_uU'+Q_vV'$ has the right side
\begin{multline*}
-(Q_{uu}\xi+Q_{uv}\zeta)U'-Q_u\xi'+(Q_{uv}\xi+Q_{vv}\zeta)V'+Q_v\zeta'\\
=2JQ_{uv}U'V'-J(Q_{uu}U'^2+Q_{vv}V'^2)-Q_u(JU')'-Q_v(JV')'=4JQ_{uv}U'V'-(JQ')' .
\end{multline*}
Since $U'V'=e^{-2Q}$, this is $J''-(JQ')'=\beta'$ by~\eqref{eq:J}.

At fixed $z$ the position $(U,V,b,\sigma z)$ has the derivatives $(JU',-JV',0,0)$ with respect to $a$ and $(0,0,1,0)$ with respect to $b$. By~\eqref{eq:metric} they are orthogonal to each other and to $k_h$, and their squared lengths are $e^{2(G+P)}J^2U'V'=e^{-2P}J^2$ and $R^2e^{2P}$. The derivatives at fixed $s$ in~\eqref{eq:D} differ from them by multiples of the null vector $k_h$. This does not change the inner products. So the root in~\eqref{eq:D} is $RJ$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stripes}(ii), for every $\eps\le\eps_1$]
Equation~\eqref{eq:J} is equivalent to
\begin{equation}\label{eq:Jint}
J(z)=z+\int_0^z(z-y)\,4e^{-2Q}Q_{uv}J\,dy .
\end{equation}
By~\eqref{eq:Q} the factor $4e^{-2Q}Q_{uv}$ is $O(\eps)$. If $m(z)$ is the maximum of $|J|$ on $[0,z]$ with $z\le2$, then $m(z)\le z+O(\eps)m(z)$. So for small $\eps_1$ we have $m(z)\le2z$, and by~\eqref{eq:Jint}
\begin{equation}\label{eq:Jz}
J=z+O(\eps z),\qquad J'=1+O(\eps).
\end{equation}
We decrease $\eps_1$ so that $0.9z\le J\le1.1z$. By~\eqref{eq:speed} and $\frac34x\le\rho(x)\le x$,
\[
0.675\,z\cosh a\le\tfrac38(U+V)\le R(U,V)\le\tfrac12(U+V)\le1.1\,z\cosh a .
\]
With~\eqref{eq:area} this gives $0.6N^2z^2\le D_h^2\le1.21N^2z^2$, and $0.9Nz\le s\le1.1Nz$ by~\eqref{eq:speed}. Hence
\begin{equation}\label{eq:Dbounds}
\tfrac12s\le D_h(s)\le2s .
\end{equation}
The same is true for $D_0$. Since $D_h(s)>0$ for $s>0$, no point of the ray is conjugate to the observer.
\end{proof}

\section{The stripes}

\begin{lemma}\label{lem:key}
For $0\le z\le2$,
\begin{equation}\label{eq:key}
J(z)=z-2\eps^2\cos\frac{2a}h\,\Lambda(a,z)+O(\eps^3+\eps h),\quad
\Lambda(a,z)=\frac1{\cosh a}\int_0^z(z-y)A(e^ay)A(e^{-a}y)\,dy .
\end{equation}
\end{lemma}

\begin{proof}
We insert the formula for $Q_{uv}$ in~\eqref{eq:Q} into~\eqref{eq:Jint} and use~\eqref{eq:Pest}.

\emph{The terms that are linear in $P_u,P_v$.} Up to $O(\eps h)$ they give
\[
-\int_0^zc_u\cos\frac{\log U}h\,dy-\int_0^zc_v\cos\frac{\log V}h\,dy,\qquad c_u=2\eps(z-y)e^{-2Q}J\rho'(V)A(U)R^{-3/2},
\]
and $c_v$ is obtained by exchanging $U$ and $V$. By~\eqref{eq:Q}, \eqref{eq:speed} and~\eqref{eq:Jz}, $c_u$ and its derivative with respect to $y$ are $O(\eps)$ where $U\ge\delta$. As in Lemma~\ref{lem:close} the integrals are $O(\eps h)$.

\emph{The product.} By~\eqref{eq:Pest}, $P_uP_v=\eps^2A(U)A(V)R^{-1}\cos(\frac1h\log U)\cos(\frac1h\log V)+O(\eps^2h)$. So the term $-P_uP_v$ gives, up to $O(\eps^2h)$,
\[
-2\eps^2\int_0^z(z-y)e^{-2Q}\frac JRA(U)A(V)\Bigl(\cos\frac{\log U+\log V}h+\cos\frac{\log U-\log V}h\Bigr)dy .
\]
The integrand vanishes unless $U,V\ge\delta$. The derivative of $\log U+\log V$ has a positive lower bound there. By Lemma~\ref{lem:osc} the first cosine contributes $O(\eps^2h)$. For the second one, Lemma~\ref{lem:close} gives $U=e^ay(1+O(\eps h))$ and $V=e^{-a}y(1+O(\eps h))$, so
\[
\log U-\log V=2a+O(\eps h),\qquad\cos\frac{\log U-\log V}h=\cos\frac{2a}h+O(\eps).
\]
The remaining factor is slowly varying. We have $e^{-2Q}=1+O(\eps)$, and where $U,V\ge\delta$, the parameter $y$ is bounded from below, $J=y+O(\eps)$, and $R=\frac12(U+V)+O(\eps^2)=y\cosh a+O(\eps)$ by~\eqref{eq:rhobounds}. So $J/R=1/\cosh a+O(\eps)$ there. Moreover $A(U)A(V)=A(e^ay)A(e^{-a}y)+O(\eps h)$. Hence
\[
e^{-2Q}\frac JRA(U)A(V)=\frac{A(e^ay)A(e^{-a}y)}{\cosh a}+O(\eps)\qquad(0<y\le2),
\]
and the second cosine contributes $-2\eps^2\cos(2a/h)\Lambda(a,z)+O(\eps^3)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stripes}(iii)]
Let $0<s\le1$ and $S(z)=s$, and let $z_0=s/N$. For $g_0$ we have $J=z$, so $D_0(s)^2=\cosh a\cosh^2b\,R_0z_0$ with $R_0=R(e^az_0,e^{-a}z_0)$. By~\eqref{eq:zz0}, $R(U(z),V(z))=R_0+O(\eps h)$. Since $\Lambda$ is Lipschitz in $z$, Lemma~\ref{lem:key} and~\eqref{eq:zz0} give $J(z)=z_0-2\eps^2\cos(2a/h)\Lambda(a,z_0)+O(\eps^3+\eps h)$. With~\eqref{eq:area} we obtain
\begin{equation}\label{eq:diff}
D_h(s)^2-D_0(s)^2=-2\eps^2\cos\frac{2a}h\,\cosh a\cosh^2b\,R_0\,\Lambda(a,z_0)+E,\qquad|E|\le K_1(\eps^3+\eps h),
\end{equation}
with a constant $K_1$ that depends only on $B$.

Now let $\frac12\le s\le1$ and $m=\frac12e^{-2B}$. Since $N\le e^{2B}$, we have $z_0\ge m$. If $y\ge\frac m2$, then $e^{\pm a}y\ge\frac14e^{-3B}=2\delta$, so $A(e^ay)=A(e^{-a}y)=1$. Therefore
\[
\Lambda(a,z_0)\ge\frac1{\cosh a}\int_{m/2}^{z_0}(z_0-y)\,dy\ge\frac{m^2}8e^{-B},\qquad R_0\ge\tfrac34z_0\cosh a\ge\tfrac34m .
\]
So the factor of $-2\eps^2\cos(2a/h)$ in~\eqref{eq:diff} is at least $c:=\frac3{32}m^3e^{-B}$. We fix $\eps<\eps_1$ with $K_1\eps\le\frac12c\eta$, and then $h_*\le1$ with $K_1h_*\le\frac12c\eta\eps$. For $0<h<h_*$ we get $|E|\le c\eta\eps^2$, and hence
\[
\begin{aligned}
D_h(s)^2-D_0(s)^2&\le-c\eta\eps^2&&\text{if }\cos(2a/h)\ge\eta,\\
D_h(s)^2-D_0(s)^2&\ge c\eta\eps^2&&\text{if }\cos(2a/h)\le-\eta .
\end{aligned}
\]
By~\eqref{eq:Dbounds}, $0<D_h(s)+D_0(s)\le4$. We divide by this sum and see that (iii) holds with $d=\frac18c\eta\eps^2$. Parts (i) and (ii) were proved for all $\eps\le\eps_1$, and we take the larger one of the constants $C$ in (i) and in Theorem~\ref{thm:vacua}.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
{\sloppy Theorems~\ref{thm:vacua} and~\ref{thm:stripes} and Corollary~\ref{cor:share} have been proved in Lean~4 (version 4.35.0) with Mathlib. The names of the theorems are \texttt{crossing\_vacua} and \texttt{crossing\_distance\_stripes}, in the namespace \texttt{GravityRipples}. The corollary consists of \texttt{patches\_solidAngle}, \texttt{stripe\_fraction\_tendsto}, \texttt{almost\_whole\_sky} and \texttt{distance\_not\_tendstoInMeasure}, in the namespace \texttt{RipplesShare}. The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The formal statements define the metrics by their components in the chart $\U$, and the Christoffel symbols, the Ricci tensor and the geodesic equation by the usual coordinate formulas. They have the same hypotheses as here. They differ from the statements in this paper as follows.\par}
\begin{itemize}
\item In Theorem~\ref{thm:vacua} the uniqueness of the wave on $\Sq$ is not part of the formal statement, and of~\eqref{eq:dust} it contains only the $uu$ component and its positivity at $(1,1,0,0)$.
\item The formal version of Theorem~\ref{thm:stripes} does not repeat all of Theorem~\ref{thm:vacua} for its $\eps$ and $C$. For the chosen $\eps$ it contains that $g_0$ is a Lorentz metric with the flat start and that the $uu$ component of its Ricci tensor is positive at $(1,1,0,0)$. For every $0<h<h_*$ it gives one wave for which $g$ is a Lorentz metric with the flat start and $\Ric(g)=0$, the bounds~\eqref{eq:bounds} hold, and the rays and distances are as stated. That all of Theorem~\ref{thm:vacua} holds for the same $\eps$ and $C$ is proved here, on paper.
\item A wave in the formal statements is smooth at every point of $\Sq$ (\texttt{ContDiffAt}, for all finite orders). This is formally weaker than smoothness on one neighborhood of $\Sq$. The waves that the formal proof constructs are smooth on $\R^2$.
\item The rays are parametrized by $z=|Z|\in[0,2]$, together with their affine length $S(z)$, and every $s\in[0,1]$ is attained exactly once. The derivatives in~\eqref{eq:D} are taken at fixed $z$, which gives the same number by the proof of Lemma~\ref{lem:beam}. Part~(ii) is stated for all $z\in[0,2]$, as $(S(z)/2)^2\le D^2$. The conclusion about conjugate points is drawn from this bound here, on paper.
\item The observer enters only through the initial segment~\eqref{eq:start} in the chart and the weight $\cosh a\cosh^2b$. The Cartesian coordinates~\eqref{eq:cart}, the direction $n$, the derivation of~\eqref{eq:solid} and the interpretation of~\eqref{eq:D} as area per solid angle are not part of the proved statements. In the formal version of Corollary~\ref{cor:share} the solid angle is defined by its density $\sech a\,\sech^2b$ for both signs of $\sigma$, as in~\eqref{eq:solid}, and shares of the sky are solid angles divided by $4\pi$. That the whole sky has the solid angle $4\pi$ in this sense is not a separate formal statement. The theorems \texttt{almost\_whole\_sky} and \texttt{distance\_not\_tendstoInMeasure} are about every family of distance functions with the properties that the formal version of Theorem~\ref{thm:stripes} provides. That there is such a family is part of \texttt{almost\_whole\_sky} for the $B$ and $\eta$ chosen there. For all other $B$ and $\eta$ it follows from \texttt{crossing\_distance\_stripes}.
\end{itemize}
Remark~\ref{rem:glue} and the explicit bound $h<2B/\pi$ for the occurrence of both kinds of stripes have not been formalized. The formal proof follows the same plan as the proof given here but differs from it in details. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}, commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown summaries of recent preprints and was asked where one of them meets an old question in another field. It asked the question of this paper. The preprint was~\cite{CS26}, on compressed turbulent flows whose kinetic energy is right while the dissipation is wrong. It only gave the idea.
\item In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. Both found that the distances need not converge, with two different families of waves: GPT-6.3 Astra with crossing cylindrical waves and stripes of width proportional to $h$, Claude Opus 5.6 with nearly parallel waves and stripes of width proportional to $\sqrt h$. GPT-6.3 Astra found errors in the second construction and repaired them. Neither family is the one in this paper.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, with the family used here, and GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of this paper, and GPT-6.3 Astra checked the drafts.
\item For version 2, Claude Opus 5.6 reviewed version 1. GPT-6.3 Astra wrote the formal statement of Corollary~\ref{cor:share} and the Lean proof of it, and GPT-6.2 Sol criticized the statement. Claude Opus 5.6 wrote the changes, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked them.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:stripes} in searches through December 31, 2026, but those searches were not exhaustive. Theorem~\ref{thm:vacua} is of a known kind: exact vacuum families whose limits carry null matter are in~\cite{GW13,HL18,Tou24}, and only the particular family is chosen for our purpose. The idea that close metrics can have different beam spreading is in~\cite{GW14,BKHG17}. Several of the longer papers we read only in part, and we know the content of~\cite{Bur89} only from~\cite{HL24}. We would be glad to hear of any work that we missed.


\begin{thebibliography}{99}

\bibitem{AH07} G. Al\`i and J. K. Hunter, \emph{Diffractive nonlinear geometrical optics for variational wave equations and the Einstein equations}, Comm. Pure Appl. Math. \textbf{60} (2007), no.~10, 1522--1557. \href{https://doi.org/10.1002/cpa.20199}{doi:10.1002/cpa.20199}, \href{https://arxiv.org/abs/math/0511065}{arXiv:math/0511065}.

\bibitem{BKHG17} E. Bentivegna, M. Korzy\'nski, I. Hinder and D. Gerlicher, \emph{Light propagation through black-hole lattices}, J. Cosmol. Astropart. Phys. \textbf{2017}, no.~03, 014. \href{https://doi.org/10.1088/1475-7516/2017/03/014}{doi:10.1088/1475-7516/2017/03/014}, \href{https://arxiv.org/abs/1611.09275}{arXiv:1611.09275}.

\bibitem{Bur89} G. A. Burnett, \emph{The high-frequency limit in general relativity}, J. Math. Phys. \textbf{30} (1989), no.~1, 90--96. \href{https://doi.org/10.1063/1.528594}{doi:10.1063/1.528594}.

\bibitem{CS26} R. Cao and X. Song, \emph{Dissipation barriers and intermittency scaling in quantics tensor-train compression of turbulent flows}, preprint, December 2026. \href{https://hexagonmath.org/2612.03359v1}{hexagon:2612.03359v1}.

\bibitem{GW13} S. R. Green and R. M. Wald, \emph{Examples of backreaction of small-scale inhomogeneities in cosmology}, Phys. Rev. D \textbf{87} (2013), no.~12, 124037. \href{https://doi.org/10.1103/PhysRevD.87.124037}{doi:10.1103/PhysRevD.87.124037}, \href{https://arxiv.org/abs/1304.2318}{arXiv:1304.2318}.

\bibitem{GW14} S. R. Green and R. M. Wald, \emph{How well is our Universe described by an FLRW model?}, Classical Quantum Gravity \textbf{31} (2014), no.~23, 234003. \href{https://doi.org/10.1088/0264-9381/31/23/234003}{doi:10.1088/0264-9381/31/23/234003}, \href{https://arxiv.org/abs/1407.8084}{arXiv:1407.8084}.

\bibitem{Har15} A. I. Harte, \emph{Optics in a nonlinear gravitational plane wave}, Classical Quantum Gravity \textbf{32} (2015), no.~17, 175017. \href{https://doi.org/10.1088/0264-9381/32/17/175017}{doi:10.1088/0264-9381/32/17/175017}, \href{https://arxiv.org/abs/1502.03658}{arXiv:1502.03658}.

\bibitem{HL18} C. Huneau and J. Luk, \emph{High-frequency backreaction for the Einstein equations under polarized $\mathbb U(1)$-symmetry}, Duke Math. J. \textbf{167} (2018), no.~18, 3315--3402. \href{https://doi.org/10.1215/00127094-2018-0035}{doi:10.1215/00127094-2018-0035}, \href{https://arxiv.org/abs/1706.09501}{arXiv:1706.09501}.

\bibitem{HL24} C. Huneau and J. Luk, \emph{High-frequency solutions to the Einstein equations}, Classical Quantum Gravity \textbf{41} (2024), no.~14, 143002. \href{https://doi.org/10.1088/1361-6382/ad5487}{doi:10.1088/1361-6382/ad5487}, \href{https://arxiv.org/abs/2404.07659}{arXiv:2404.07659}.

\bibitem{LR20} J. Luk and I. Rodnianski, \emph{High-frequency limits and null dust shell solutions in general relativity}, preprint, 2020. \href{https://arxiv.org/abs/2009.08968}{arXiv:2009.08968}.

\bibitem{Per04} V. Perlick, \emph{Gravitational lensing from a spacetime perspective}, Living Rev. Relativ. \textbf{7} (2004), 9. \href{https://doi.org/10.12942/lrr-2004-9}{doi:10.12942/lrr-2004-9}, \href{https://arxiv.org/abs/1010.3416}{arXiv:1010.3416}.

\bibitem{SZH26} S. J. Szybka, A. A. Zychowicz and D. Hunik, \emph{Backreaction of Halilsoy and Chandrasekhar waves}, Phys. Rev. D \textbf{113} (2026), no.~8, 084006. \href{https://doi.org/10.1103/5fcm-qmm9}{doi:10.1103/5fcm-qmm9}, \href{https://arxiv.org/abs/2509.04230}{arXiv:2509.04230}.

\bibitem{Tou24} A. Touati, \emph{The reverse Burnett conjecture for null dusts}, preprint, 2024, revised 2025. \href{https://arxiv.org/abs/2402.17530}{arXiv:2402.17530}.

\end{thebibliography}
\end{document}